\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.28in,textheight=8.94in,centering,headsep=17pt]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage{color}
\definecolor{ink}{gray}{0}
\usepackage[pdfencoding=auto,bookmarksnumbered,colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdftitle={A sharp determinant bound for the largest zero of a mixed characteristic polynomial},
 pdfauthor={Kevin Cui},pdfsubject={Matrix analysis},pdflang={en-US},
 pdfkeywords={mixed characteristic polynomials, matrix geometric mean, real stability, lattice coverings}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}

\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\HH}{\mathcal H}
\newcommand{\bb}{\mathbb B}
\newcommand{\trp}{\mathsf T}
\newcommand{\dual}{-\mathsf T}
\newcommand{\op}{\mathrm{op}}
\newcommand{\one}{\mathbf 1}
\newcommand{\g}{g_0}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Sym}{Sym}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\title[Geometric means and mixed characteristic roots]
{A sharp determinant bound for the largest zero\\ of a mixed characteristic polynomial}
\author{Kevin Cui}
\date{December 28, 2026}
\subjclass[2020]{15A18, 15A42, 26C10, 11H31}
\keywords{Mixed characteristic polynomial, matrix geometric mean, real stability,
Laguerre polynomial, lattice covering}
\thanks{The lattice application builds on the author's working paper
\cite{Cui} and the related preprint \cite{Lift}.
The latter treats the diagonal case and supplies the geometric inputs
reproved in Appendix~\ref{sec:cover}. Sections~1--5 here develop the
matrix inequality. A disclosure on AI use appears at the end.}
\begin{document}
\begin{abstract}
We determine the minimum of the largest zero of a mixed characteristic
polynomial of positive definite matrices with prescribed product of
determinants. The unique minimizer consists of equal scalar matrices,
and the minimum is given by a Laguerre zero. The key inequality is local.
Replacing any two arguments by their matrix geometric mean strictly
decreases the largest zero unless they coincide, even with the other
arguments fixed. We give a quantitative estimate for the decrease,
compare all ordinary derivatives, and extend the bound to homogeneous
polynomials stable on the positive definite cone with a normalized
first derivative. As an application, we determine the asymptotic cost
of a row selection method for modular matrix rounding that permits
arbitrary correlations within each row.
\end{abstract}
\maketitle
\markboth{Kevin Cui}{Geometric means and mixed characteristic roots}

\section{Introduction}

Let \(A_1,\ldots,A_m\) be positive definite Hermitian matrices of
order \(n\). Their mixed characteristic polynomial is
\begin{equation}\label{mcp}
 \mu_{\A}(x)=
 \left.\prod_{i=1}^m(1-\partial_{z_i})
 \det\left(xI_n+\sum_{i=1}^m z_i A_i\right)\right|_{z=0}.
\end{equation}
Write \(r(\A)\) for its largest zero. If \(v_i\) are independent
random columns with \(\E v_i v_i^*=A_i\), then \(\mu_{\A}\) is the
expected characteristic polynomial of \(\sum_i v_i v_i^*\).
Marcus, Spielman and Srivastava \cite{MSS} used the real-rootedness
of this polynomial and an upper bound on its largest zero in their
solution of the Kadison--Singer problem.

We consider a minimization problem suggested by matrix rounding.
Covering volume gives lower bounds on the determinants of the
second moment matrices \(A_i\). The interlacing method bounds the squared operator norm by the
largest zero of \eqref{mcp}. Can one lower this bound by choosing
anisotropic ellipsoids with different principal axes in different
rows?

Set
\[
 \gamma=\left(\prod_{i=1}^m\det A_i\right)^{1/(nm)},\qquad
 \delta=\min_i\lambda_{\min}(A_i),\qquad
 E=\sum_{i=1}^m\tr A_i-nm\gamma .
\]
The arithmetic--geometric mean inequality gives \(E\ge0\).
For positive integers \(d,m\) let \(L_{d,m}\) denote the largest
zero of the monic polynomial
\begin{equation}\label{lag}
 P_{d,m}(x)=(1-\partial_x)^m x^d
   =\sum_{j=0}^{\min(d,m)}(-1)^j\binom dj\binom mj j!\,x^{d-j}.
\end{equation}
After removal of a possible power of \(x\), this is a monic
generalized Laguerre polynomial of degree \(\min(d,m)\) and
parameter \(|d-m|\).

\begin{theorem}\label{main}
For every positive definite tuple \(\A\),
\begin{equation}\label{mainbound}
 r(\A)\big(r(\A)-\gamma L_{n,m}\big)\ \ge\ \delta E.
\end{equation}
In particular, at fixed product of determinants the minimum of
\(r(\A)\) is \(\gamma L_{n,m}\). It is attained precisely when
\(A_1=\cdots=A_m=\gamma I_n\).
\end{theorem}

The extremal value follows from a two-argument comparison.
For positive definite \(A,B\) put
\[
 A\#B=A^{1/2}(A^{-1/2}BA^{-1/2})^{1/2}A^{1/2}.
\]
This is the matrix geometric mean \cite{Bhatia}. It satisfies
\((\det(A\#B))^2=\det A\det B\).

\begin{theorem}\label{local}
Let \(\A\) contain the two entries \(A,B\), and replace them by
\(C,C\), where \(C=A\#B\), to obtain \(\B\). Set
\(\Delta=\tr(A+B-2C)\) and \(\delta_C=\lambda_{\min}(C)\).
Then
\begin{align}
 r(\A)\big(r(\A)-r(\B)\big)&\ge\delta_C\Delta,\label{pairgap}\\
 \mu_{\B}(x)&\ge e^{\Delta/x}\mu_{\A}(x)
                   \qquad (x>r(\A)).\label{pairexp}
\end{align}
If \(A\ne B\), then \(r(\B)<r(\A)\). The remaining arguments may
be arbitrary positive semidefinite matrices.
\end{theorem}

The comparison uses only two directional derivatives of the
polynomial left by the other arguments. Its logarithmic gradient
is positive on positive directions. Its negative logarithmic Hessian
is nonnegative on \emph{pairs} of positive directions. Positive semidefiniteness of a quadratic form alone would not give
this sign on two different arguments.
A simultaneous diagonalization by congruence of just \(A,B\) makes
both inequalities effective. The other matrices never need to
share a basis with the pair.

\subsection*{Why the choice of mean matters}
Consider \(A=\operatorname{diag}(1+u,1-u)\) and
\(B=\operatorname{diag}(1-u,1+u)\), where \(0<u<1\). Here
\[
 \mu_{A,B}(x)=x^2-4x+2+2u^2,\qquad r(A,B)=2+\sqrt{2-2u^2}.
\]
Replacing both matrices by their arithmetic mean increases the
largest zero to \(2+\sqrt2\). The geometric replacement decreases
it to \((2+\sqrt2)\sqrt{1-u^2}\).
For a pair that does not commute, take
\[
 A=\begin{pmatrix}5&1\\1&1\end{pmatrix},\qquad
 B=\begin{pmatrix}5&4\\4&4\end{pmatrix},\qquad
 C=\begin{pmatrix}4&2\\2&2\end{pmatrix}.
\]
One checks \(CA^{-1}C=B\) and \(AB\ne BA\). The pair step
changes \(x^2-15x+17\) to \(x^2-12x+8\). The common matrix
\(C\) is still anisotropic, and the minimizing pair is \(2I,2I\).

\subsection*{Related work}
The trace-constrained extremal problem in \cite[Section 7.2]{MSS}
asks for a maximum under a fixed matrix sum and a trace cap.
Xu and Xu \cite{Xu} give counterexamples to the proposed scalar
maximizer, already among diagonal matrices. The geometric operation
here preserves the determinant product and generally changes the
sum. A different extremal principle is Gurvits's theorem
\cite{Gurvits} for the mixed discriminant of a doubly stochastic
tuple. For \(m=n\) that discriminant, up to normalization and
sign, is the constant term of \(\mu_{\A}\). Here the sum of the
matrices and their individual traces are free, and the objective
is the largest zero.

Br\"and\'en \cite{Branden} developed mixed characteristic polynomials
for hyperbolic polynomials. Our argument applies to homogeneous
polynomials on Hermitian matrices that are stable in positive definite
directions and have an isotropic first derivative at the identity.
This includes derivatives of the determinant. In particular, the
same scalar tuple minimizes the largest zero of \emph{each}
nonconstant ordinary derivative of \eqref{mcp}. We also obtain
coefficientwise comparison after translating to the right of the
largest zero.

The lattice problem in Section~\ref{sec:application} permits a
different second moment matrix for each row. A diagonal restriction
reduces \eqref{mcp} to a weighted matching polynomial, as in the
preprint \cite{Lift}. Theorem~\ref{main} removes this restriction.
It determines a limitation of the row selection bound, leaving
open how much smaller the norm of an actual rounding can be.

\section{Stable polynomials and directional derivatives}\label{sec:stable}

Let \(\HH_n\) be the real vector space of Hermitian \(n\)-by-\(n\)
matrices. A polynomial on this space with real coefficients is
\emph{stable} if its complexification is nonzero at \(X+iY\)
for \(X,Y\in\HH_n\) and \(Y\succ0\). Let \(h\) be homogeneous
of degree \(d\ge1\), stable, and normalized by
\begin{equation}\label{normal}
 h(I)=1,\qquad D_Hh(I)=\tau(H):=\frac dn\tr H .
\end{equation}
Here \(D_H\) denotes differentiation in direction \(H\). Homogeneity
gives \(h(Y)\ne0\) for \(Y\succ0\), hence \(h(Y)>0\) by connectedness.
For a list \(\mathcal R\) of positive semidefinite matrices write
\[
 Q(X)=\prod_{H\in\mathcal R}(1-D_H)h(X),\qquad
 q(x)=Q(xI).
\]
The empty product is allowed. All the differential operators
commute. We write \(r_Q\) for the largest zero of \(q\).

For background on real stability see \cite{Wagner}. We give the
directional facts used below. If \(Q\) is stable and
\(H\succeq0\), then \(z\mapsto Q(X+iY+zH)\), \(Y\succ0\), has
all its zeros strictly below the real axis if it is nonconstant.
Its logarithmic derivative at zero has strictly negative imaginary
part in that case, and is zero otherwise. In particular,
\((1-D_H)Q\) is stable. Thus every \(Q\) above is stable with
leading homogeneous term \(h\), and \(q\) is monic and real-rooted.

\begin{lemma}\label{motion}
Let \(X\in\HH_n\), \(U\succ0\) and \(V\succeq0\).
The ordered zeros of \(y\mapsto Q(X+yU+sV)\) are nonincreasing
functions of real \(s\). Moreover, for each real \(s\),
\[
 \frac{D_V Q(X+yU+sV)}{Q(X+yU+sV)}
   =\sum_j\frac{b_j}{y-\xi_j},\qquad b_j\ge0,
\]
where the \(\xi_j\) are its distinct denominator zeros and
\(\sum_j b_j=D_V h(U)/h(U)\).
\end{lemma}
\begin{proof}
The polynomial in \(y\) has real coefficients, no upper half-plane
zero, and constant leading coefficient \(h(U)>0\). For \(\Im y>0\),
the logarithmic derivative in the \(s\) direction has nonpositive
imaginary part by the preceding argument. It is a strictly proper
rational function of \(y\). Each pole is real and simple with
nonnegative residue, as is seen by approaching the pole along
upper semicircles. The coefficient of \(1/y\) gives the stated sum.

Away from finitely many values of \(s\) the distinct zeros vary
smoothly with constant multiplicities. To see this, take the
square-free part over \(\R(s)\) and exclude the zeros of the
denominators, leading coefficients and discriminant. At a zero
of multiplicity \(k_j\) logarithmic differentiation gives
\(b_j=-k_j\xi_j'(s)\). Continuity of the ordered zeros across the
exceptional set proves monotonicity.
\end{proof}

\begin{lemma}\label{barrier}
All zeros of \(q\) are nonnegative. At \(x>r_Q\) define the linear
and symmetric bilinear forms
\[
 \ell(H)=\frac{D_H Q(xI)}{q(x)},\qquad
 G(H,K)=\ell(H)\ell(K)-\frac{D_H D_K Q(xI)}{q(x)} .
\]
Then for \(H,K\succeq0\),
\begin{equation}\label{positivity}
 \ell(H)\ge\tau(H)/x,\qquad G(H,K)\ge0 .
\end{equation}
Applying \(1-D_H\) with \(H\succ0\) increases the largest zero
strictly.
\end{lemma}
\begin{proof}
Start with \(q(x)=x^d\). At each step the new polynomial on the
scalar line is \(q(x)(1-\ell(H))\). By Lemma~\ref{motion} with
\(U=I\), the rational function \(\ell(H)\) has nonnegative residues
of sum \(\tau(H)\). Thus if \(q\) has no negative zeros, neither
does the new polynomial. This proves the assertion by induction
and also the lower bound on \(\ell(H)\). For \(H\succeq cI\),
\(c>0\), the function \(\ell(H)\) is at least \(c q'(x)/q(x)\)
above the largest zero. It tends to zero at infinity, hence the
new largest zero lies strictly to the right of \(r_Q\).

For \(H\succ0\), all zeros of \(y\mapsto Q(xI+yH)\) are negative.
Indeed the largest zero on the scalar line cannot increase on
adding \(yH\), \(y\ge0\), by Lemma~\ref{motion}. Apply the partial
fraction assertion of that lemma to
\(D_K Q(xI+yH)/Q(xI+yH)\). Its derivative at \(y=0\) is nonpositive
and equals \(-G(H,K)\). Continuity extends the conclusion to
\(H\succeq0\).
\end{proof}

\section{The two-argument comparison}\label{sec:two}

For the \(Q\) of Section~\ref{sec:stable}, let
\(q_{A,B}(x)=[(1-D_A)(1-D_B)Q](xI)\), and write \(r_{A,B}\)
for its largest zero. The basic factorization, valid for \(x>r_Q\),
is
\begin{equation}\label{split}
 \frac{q_{A,B}(x)}{q(x)}
 = (1-\ell(A))(1-\ell(B))-G(A,B).
\end{equation}

\begin{lemma}\label{geometric}
For \(A,B\succ0\) and \(C=A\#B\), at every \(x>r_Q\),
\[
 \ell(C)\le\tfrac12(\ell(A)+\ell(B)),\qquad G(C,C)\le G(A,B).
\]
In addition, \(A+B-2C\succeq0\), with equality precisely for \(A=B\).
\end{lemma}
\begin{proof}
There are rank-one positive semidefinite matrices \(U_j\) and
positive numbers \(a_j,b_j\) such that
\[
 A=\sum_j a_j U_j,\quad B=\sum_j b_j U_j,\quad
 C=\sum_j\sqrt{a_j b_j}\,U_j .
\]
Indeed, if \(w_j\) are orthonormal eigenvectors of
\(A^{-1/2}BA^{-1/2}\), take \(U_j=A^{1/2}w_jw_j^*A^{1/2}\),
\(a_j=1\), and \(b_j\) the corresponding eigenvalues. Then
\(A+B-2C=\sum_j(\sqrt{a_j}-\sqrt{b_j})^2 U_j\).
For the second inequality the exact difference is
\[
 G(A,B)-G(C,C)
 =\frac12\sum_{j,k}G(U_j,U_k)
       \left(\sqrt{a_j b_k}-\sqrt{a_k b_j}\right)^2 .
\]
Every summand is nonnegative by Lemma~\ref{barrier}.
\end{proof}

\begin{proposition}\label{quant}
Let \(A,B,C\) be as in Lemma~\ref{geometric}. Put \(r=r_{A,B}\),
\(s=r_{C,C}\), \(c=\lambda_{\min}(C)\), and
\(D=\tau(A+B-2C)\). Then
\[
 r(r-s)\ge cD,\qquad q_{C,C}(x)\ge e^{D/x}q_{A,B}(x)
                 \quad(x>r).
\]
\end{proposition}
\begin{proof}
At \(x\ge r\) write \(a=\ell(A)\), \(b=\ell(B)\), \(w=\ell(C)\).
Strict increase on adjoining a positive definite direction shows
that \(r\) is larger than the zeros of \(q\) and of each of its
two single-direction modifications. Thus
\(0\le w\le(a+b)/2<1\) and \(0\le a,b<1\).
Set \(u=(1-a)(1-b)\) and \(v=(1-w)^2\). Then
\(v\ge u\), and for \(x>r\), \eqref{split} gives
\[
 \frac{q_{C,C}(x)}{q_{A,B}(x)}
 \ge\frac{v-G(A,B)}{u-G(A,B)}
 \ge\frac vu .
\]
The logarithm of the last quotient is at least \(a+b-2w\).
Indeed, expand \(-\log(1-z)\) in powers of \(z\) and use
\(a^k+b^k\ge2w^k\) for each \(k\ge1\). By \eqref{positivity},
\(a+b-2w\ge D/x\). This proves the polynomial comparison and
shows \(s\le r\).

For the displacement of the zero define, with the dependence on
\(x\) now explicit,
\[
 F(x)=\ell_x(C)+\sqrt{G_x(C,C)}\qquad (x>r_Q).
\]
At \(s\), the identity \eqref{split} and strict increase on adding
the second copy of \(C\) give \(F(s)=1\).
At \(r\), the same identity for \(A,B\) gives
\begin{equation}\label{Fmax}
 F(r)\le w+\sqrt{(1-a)(1-b)}
       \le 1-\tfrac12(a+b-2w)\le1-\frac{D}{2r}.
\end{equation}
To bound the drop in \(F\), let \(z_j(x)>0\) be the ordered zeros
of \(z\mapsto Q(xI-zC)\), counted with multiplicities. They are
positive by Lemma~\ref{motion} and the argument of
Lemma~\ref{barrier}. With \(p_j(x)=1/z_j(x)\), logarithmic
differentiation in the direction \(C\) yields
\[
 F(x)=\sum_j p_j(x)+\left(\sum_j p_j(x)^2\right)^{1/2}.
\]
In particular, \(p_j(s)\le1/2\) for every \(j\).
As \(0\preceq(r-s)I\preceq (r-s)C/c\), Lemma~\ref{motion}
applied in the \(C\) direction gives
\[
 z_j(s)\le z_j(r)\le z_j(s)+(r-s)/c .
\]
For the second inequality add \((r-s)(C/c-I)\) to \(rI\) and
observe that the resulting polynomial is a translate of the one
at \(sI\). Therefore
\[
 p_j(r)\ge\frac{p_j(s)}{1+(r-s)p_j(s)/c}
          \ge\frac{p_j(s)}{1+(r-s)/(2c)} .
\]
It follows that \(F(r)\ge1/(1+(r-s)/(2c))\).
Combining this with \eqref{Fmax} gives
\(D/(2r)\le (r-s)/(2c+r-s)\le (r-s)/(2c)\), as claimed.
\end{proof}

Taking \(h=\det\) proves Theorem~\ref{local}. In particular,
a nonzero trace defect gives a strictly smaller root even if
the largest zero belonging to the remaining directions is multiple.

\begin{remark}\label{geodesic}
There is also a continuous version of the qualitative comparison.
Replace \(A,B\) by \(A\#_t B,A\#_{1-t}B\), with exponent \(t\)
in the formula for the geometric mean and \(0\le t\le1\).
In the proof of Lemma~\ref{geometric} the new coefficients are
\(a_j^{1-t}b_j^t,b_j^{1-t}a_j^t\). The sum of their cross products
at \(j,k\) is at most \(a_jb_k+b_ja_k\) by weighted arithmetic
and geometric means. Each new \(\ell\)-value is bounded above by
the corresponding arithmetic interpolation. The product of their
two complements is therefore at least \(u\) at \(x\ge r\), strictly
larger for \(A\ne B\) and \(0<t<1\), by \eqref{positivity}.
Equation~\eqref{split} gives strict decrease in the largest zero
in this case. Applying the comparison to any intermediate pair
gives monotonicity up to \(t=1/2\).
\end{remark}

\section{Global minimization and all ordinary derivatives}\label{sec:global}

Write \(p_{h,\A}(x)=[\prod_i(1-D_{A_i})h](xI)\) and
\(r_h(\A)=\lambda_{\max}(p_{h,\A})\), where \(\lambda_{\max}\)
of a real-rooted polynomial means its largest zero.
Let \(h\) satisfy the hypotheses of Section~\ref{sec:stable}.
Keep \(\gamma,\delta,E\) from the introduction, and define
\[
 E_h=\sum_i\tau(A_i)-md\gamma=(d/n)E,\qquad
 P_{d,m,\gamma}(x)=\gamma^d P_{d,m}(x/\gamma).
\]

\begin{theorem}\label{general}
If \(r=r_h(\A)\), then
\begin{align}
 r(r-\gamma L_{d,m})&\ge\delta E_h,\label{hgap}\\
 p_{h,\A}(x)&\le e^{-E_h/x} P_{d,m,\gamma}(x)\qquad(x>r).
 \label{hexp}
\end{align}
The minimum of \(r\) at fixed \(\gamma\) is attained only at the
tuple \((\gamma I,\ldots,\gamma I)\).
\end{theorem}

We first describe a reduction that also works in the presence
of any fixed list of additional positive semidefinite arguments.

\begin{lemma}\label{equalize}
Repeated geometric averaging of a selected list \(A_1,\ldots,A_m\)
has a subsequence converging to an equal list \(D,\ldots,D\)
with \((\det D)^{1/n}=\gamma\) and \(D\succeq\delta I\).
Let \(r_0,r_1\) and \(p_0,p_1\) be the corresponding largest zeros
and polynomials before and after this reduction, with the additional
arguments unchanged. If \(r_0>0\), then
\[
 r_0(r_0-r_1)\ge\delta T,\qquad
 p_1(x)\ge e^{T/x}p_0(x)\quad(x>r_0),\qquad
 T=\sum_i\tau(A_i)-m\tau(D).
\]
\end{lemma}
\begin{proof}
At each step select a pair with largest value of
\(\tau(A+B-2A\#B)\). If the list has one entry, there is nothing
to do. All entries stay in the compact interval
\(\delta I\preceq A_i\preceq K I\) for the original maximum
eigenvalue \(K\). The upper bound follows by the arithmetic mean
inequality. For the lower bound use \(CA^{-1}C=B\) to obtain
\(C^2/\delta\succeq B\succeq\delta I\).
The sum of the \(\tau\)-values decreases and is bounded below.
Hence the maximum defect tends to zero. At any accumulation point
every pair must coincide by Lemma~\ref{geometric}, and the product
of determinants has been preserved. Sum the root inequalities of
Proposition~\ref{quant}, replacing the leading root factor on the
left by the original \(r_0\), and multiply the polynomial inequalities.
The trace defects telescope. Continuity of the coefficients and
ordered zeros proves the claims on the subsequence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{general}]
Apply Lemma~\ref{equalize} to the entire list. The equal list can
be analyzed through the \(d\) numbers \(\alpha_j\) in
\[
 h(xI+tD)=\prod_{j=1}^d(x+t\alpha_j).
\]
They are real by stability, and \(\alpha_j\ge\delta\) by
Lemma~\ref{motion} since \(D\succeq\delta I\). Moreover
\[
 \sum_j\alpha_j=\tau(D),\qquad
 \theta:=\left(\prod_j\alpha_j\right)^{1/d}=h(D)^{1/d}\ge\gamma .
\]
For the inequality diagonalize \(D\) in an orthonormal basis with
rank-one projections \(U_i\) and eigenvalues \(s_i\).
The polynomial \(f(z)=h(\sum_i z_i U_i)\) has nonnegative
coefficients. Indeed it is positive on the positive orthant and
real stable. In each variable at positive values of the other
variables its zeros are real and nonpositive. Partial derivatives
preserve stability or vanish \cite[Lemma 2.4]{Wagner}. Repeating this observation
gives nonnegative mixed derivatives on the positive orthant and
then at zero. The coefficients sum to \(f(\one)=1\).
Regard them as a probability distribution on exponent vectors.
Its \(i\)th coordinate has expectation \(\tau(U_i)=d/n\).
The weighted arithmetic--geometric mean inequality now gives
\[
 h(D)=f(s_1,\ldots,s_n)\ge\prod_i s_i^{d/n}=\gamma^d .
\]

Next, for the equal list, expand
\[
 p_1(x)=\left.(1-\partial_t)^m\prod_{j=1}^d(x+t\alpha_j)\right|_{t=0}
       =\sum_{k=0}^{\min(d,m)}(-1)^k(m)_k e_k(\alpha)x^{d-k},
\]
where \((m)_k=m!/(m-k)!\) and \(e_k\) is the elementary symmetric
function. The determinant polynomial for the \(d\) matrices
\(\alpha_j I_m\) in dimension \(m\) is \(x^{m-d}p_1(x)\) for
\(x>0\), by the same expansion. Thus we may apply
Lemma~\ref{equalize} to this transposed list. Its equal limit is
\(\theta I_m\), its floor is at least \(\delta\), and the trace
drop is \(m\sum_j\alpha_j-md\theta\). Restoring the power of \(x\)
gives \(P_{d,m,\theta}\). The largest positive zero and all polynomial
ratios at positive \(x\) are unaffected by this change of dimension.

Finally the roots \(\lambda_j\) of \(P_{d,m}\) are nonnegative,
sum to \(dm\), and at most \(\min(d,m)\) are positive. Hence
\(L_{d,m}\ge\max(d,m)\). The last step from \(\theta\) to
\(\gamma\) satisfies
\[
 r(\theta-\gamma)L_{d,m}\ge\delta dm(\theta-\gamma),\qquad
 \log\frac{P_{d,m,\gamma}(x)}{P_{d,m,\theta}(x)}
 =\sum_j\int_\gamma^\theta\frac{\lambda_j\,du}{x-u\lambda_j}
 \ge\frac{dm(\theta-\gamma)}{x}
\]
for \(x>r\), since \(r\ge\theta L_{d,m}\) and \(\theta\ge\delta\).
The three trace drops add to \(E_h\). Summation and multiplication
as in the lemma give \eqref{hgap} and \eqref{hexp}.
The defect \(E_h\) vanishes exactly when all \(nm\) eigenvalues
of the tuple agree. At the equal scalar tuple one obtains
\(P_{d,m,\gamma}\) directly, proving equality.
\end{proof}

Theorem~\ref{main} follows by taking \(h=\det\).
The same argument controls all ordinary derivatives, including
when the original polynomial has multiple zeros.

\begin{corollary}\label{derivs}
For \(0\le j<d\) let \(r_j\) be the largest zero of
\(p_{h,\A}^{(j)}\). Then
\[
 r_j(r_j-\gamma L_{d-j,m})\ge\delta\,\frac{d-j}{n}E,\qquad
 p_{h,\A}^{(j)}(x)\le
 e^{-(d-j)E/(nx)} P_{d,m,\gamma}^{(j)}(x)\quad(x>r_j).
\]
For \(u\ge r_h(\A)\) the polynomial in \(y\)
\[
 P_{d,m,\gamma}(u+y)-p_{h,\A}(u+y)
\]
has nonnegative coefficients. If the tuple is not scalar and
equal, every coefficient below degree \(d\) is strictly positive.
\end{corollary}
\begin{proof}
The polynomial \(h_j=D_I^j h/(d)_j\) is stable by directional
differentiation. Its degree is \(d-j\) and it satisfies
\eqref{normal} in that degree, by homogeneity. Differentiating
on the scalar line commutes with all the other directional
derivatives. Apply Theorem~\ref{general} to \(h_j\) and use Rolle's
theorem. At \(u=r_j\) strictness for an unequal tuple follows
from \(r_j>\gamma L_{d-j,m}\).
\end{proof}

\begin{remark}
The coefficient of the defect in the exponential of \eqref{hexp}
cannot be increased uniformly. The coefficient of \(x^{d-1}\)
in \(p_{h,\A}\) is \(-\sum_i\tau(A_i)\), so the logarithm of
the comparison ratio is \(E_h/x+O(x^{-2})\) at infinity.
\end{remark}

\section{Consequences and boundaries}\label{sec:consequences}

\subsection{Near minimizers}
The trace defect in Theorem~\ref{main} controls a spectral distance
without any simultaneous diagonalization. Indeed
\begin{equation}\label{distance}
 \sum_i\|A_i^{1/2}-\sqrt\gamma I\|_F^2\le E .
\end{equation}
To see this, use \(\sum_i\tr A_i^{1/2}\ge nm\sqrt\gamma\) after
expanding the squares.

\begin{corollary}\label{rigidity}
Suppose \(A_i\succeq c\gamma I\) for a fixed \(c>0\), and
\(r(\A)\le(1+\epsilon)\gamma L_{n,m}\). Then
\[
 \frac1{nm}\sum_{i=1}^m
   \big\|(A_i/\gamma)^{1/2}-I\big\|_F^2
 \le\frac{\epsilon(1+\epsilon)}{c}
       \frac{(\sqrt n+\sqrt m)^4}{nm}.
\]
In particular the mean squared deviation tends to zero with
\(\epsilon\), uniformly when \(m/n\) stays in a compact subinterval
of \((0,\infty)\).
\end{corollary}
\begin{proof}
Combine \eqref{distance} and \eqref{mainbound} with the upper
bound in the next lemma.
\end{proof}

\begin{lemma}\label{asym}
For all \(d,m\ge1\),
\[
 L_{d,m}\le(\sqrt d+\sqrt m)^2,\qquad
 \frac{L_{d,m}}{(\sqrt d+\sqrt m)^2}=1+O(\min(d,m)^{-1/2})
\]
as both dimensions grow, uniformly in their ratio.
\end{lemma}
\begin{proof}
Let \(k=\min(d,m)\), \(a=|d-m|\). After deleting the factor
\(x^{d-k}\) in \eqref{lag}, one obtains \(P_{k,k+a}\).
The coefficient formula gives the recurrence
\[
 P_{j,j+a}=(x-2j-a+1)P_{j-1,j-1+a}
               -(j-1)(j+a-1)P_{j-2,j-2+a}
\]
for \(j\ge2\), starting with \(1,x-a-1\).
Thus the matrix with diagonal \(2j+a-1\), \(1\le j\le k\),
and entries \(\sqrt{j(j+a)}\) on the two adjacent diagonals
between \(j\) and \(j+1\), has largest eigenvalue \(L_{d,m}\).
Its maximum row sum gives the upper bound. The indicator of the
last \(\ell=\lfloor\sqrt k\rfloor\) entries gives the lower bound
\[
 d+m-2\ell+2(1-1/\ell)\sqrt{(d-\ell)(m-\ell)}
\]
by the Rayleigh quotient.
\end{proof}

\subsection{Forms without unitary invariance}
The hypothesis \eqref{normal} concerns only the first derivative.
For instance, let \(S_1,\ldots,S_l\) be nonempty coordinate subsets
of \(\{1,\ldots,n\}\) in which each index occurs \(b\) times. For
the product of principal minors
\[
 h(X)=\prod_{j=1}^l\det X[S_j,S_j]
\]
one has \(d=bn\) and \(D_Hh(I)=b\tr H\). Each principal block of a
positive definite matrix is positive definite, which proves stability.
Theorem~\ref{general} and Corollary~\ref{derivs} apply even to
overlapping subsets. For example, on a cycle take the two-element
sets corresponding to its edges. The resulting product usually
depends on the choice of coordinate axes.

The normalization cannot be dropped without changing the conclusion.
For \(n=2\), \(h(X)=X_{11}\), and the single argument
\(\operatorname{diag}(s,s^{-1})\), the largest zero is \(s\), which
can tend to zero while the determinant stays one. The pair comparison
itself still has content in this setting. Whenever \(D_Hh(I)>0\)
for \(H\succ0\), the proof of Proposition~\ref{quant} works with
\(\tau(H)=D_Hh(I)\), but the strict decrease can disappear in
directions undetected by this functional.

\subsection{Fixed additional arguments}
For a fixed list \(\mathcal R\) of positive semidefinite matrices,
consider the minimization of \(r_h(\mathcal R,A_1,\ldots,A_m)\)
over \(\prod_i\det A_i=\gamma^{nm}\). Lemma~\ref{equalize}
reduces the infimum exactly to
\[
 \min_{\substack{D\succ0\\ \det D=\gamma^n}}
         r_h(\mathcal R,\underbrace{D,\ldots,D}_{m}).
\]
Indeed, bounded largest zero bounds the sum of the roots and
therefore \(\sum_i\tau(A_i)\). A fixed positive determinant product
then bounds all eigenvalues away from zero. Thus a minimizer exists,
and Proposition~\ref{quant} forces all the free arguments of every
minimizer to agree. The fixed arguments need not commute with the
free ones. In contrast with the unconstrained problem, a common
minimizer need not be scalar.

For an example take \(h=\det\) in dimension two, one fixed matrix
\(\operatorname{diag}(4,1)\) and one free argument of determinant
one. At the scalar argument the polynomial is \(x^2-7x+5\).
At the free argument \(\operatorname{diag}(1/2,2)\) it is
\(x^2-(15/2)x+17/2\), whose largest zero is smaller.

\section{An application to row selection}\label{sec:application}

\subsection{Conditional second moments}
We work over the reals in this section. For each of \(m\) rows of
length \(n\) we may choose a representative from a prescribed
lattice translate. The translate can depend on rows already chosen.
We first recall why arbitrary second moments, including correlations
within a row, lead to \eqref{mcp}.

\begin{lemma}\label{select}
Let \(W\) be an \(m\)-by-\(n\) matrix whose rows, written as columns
\(w_i\), are chosen in a fixed order from finite sets. Suppose at
every history of positive probability that
\(\E[w_iw_i^{\trp}\mid\text{earlier rows}]=A_i\), independent of
the history. Then some outcome satisfies
\(\|W\|_{\op}\le \sqrt{r(\A)}\).
\end{lemma}
\begin{proof}
For every matrix \(X\), the identity
\(\det(X-ww^{\trp})=(1-D_{ww^{\trp}})\det X\) follows from
affinity along a rank-one line. Integrating in reverse order gives
\(\E\det(xI-W^{\trp}W)=\mu_{\A}(x)\), since each averaged operator
has fixed coefficients. At an intermediate stage the initial
determinant is translated by the negative Gram matrix of earlier
rows. Giving the next row any distribution on its feasible children
merely replaces one operator by \(1-D_H\) for some \(H\succeq0\).
All subsequent operators are unchanged. The stability argument of
Section~\ref{sec:stable} therefore makes every convex combination
of the child polynomials real-rooted. The usual interlacing selection
\cite{MSSI,MSS} now applies. Indeed, if all child largest zeros
exceeded the parent's, choose \(t\) strictly between them and
the parent's largest zero. Some child polynomial is positive at
\(t\), as the parent is. Along the segment to that child the largest
zero would cross \(t\), contradicting positivity. Iterate to a leaf.
\end{proof}

\subsection{Volume and the cost of rounding}
For a full lattice \(L\) let \(R(L)\) be its Euclidean covering
radius, \(L^*\) its dual, and \(\kappa_j\) the volume of the
Euclidean unit ball \(\bb_j\) in dimension \(j\). Fix invertible
matrices \(U,V\) of orders \(m,n\), with \(U\) lower triangular,
and put \(\alpha_i=|U_{ii}|\). A tuple \(\A\) of second moments is
\emph{admissible} if for each \(i\) and every \(x\in\R^n\) there is
a finitely supported random vector \(w\) in
\[
 x+\alpha_i^{-1}V^{\dual}\Z^n,\qquad \E ww^{\trp}=A_i .
\]
The moment matrix may depend on \(i\). In particular, there is no
common diagonalization requirement.

This setting occurs in an integral lift of the family of evaluations
\(u^{\trp}C y\) modulo an integer \(M\ge2\) \cite{Cui,Lift}.
Choose one representative \(u\) of each class modulo \(M\) in
\(\Z^m\) and one \(y\) of each class in \(\Z^n\), by choosing
closest lattice points so that
\[
 \|Uu\|\le M R(U\Z^m),\qquad \|Vy\|\le M R(V\Z^n).
\]
These choices must work simultaneously for all residue matrices.
For each prescribed residue matrix choose the rows of the integral
representative \(C\) from last to first. Since \(U^{\dual}\) is
upper triangular, the \(i\)th row of
\(W=U^{\dual}(C/M)V^{-1}\), transposed, ranges over a translate of
the stated lattice. Lemma~\ref{select} and
\(u^{\trp}C y=M(Uu)^{\trp}W(Vy)\) give the simultaneous bound
\begin{equation}\label{cost}
 |u^{\trp}C y|\le M^3 R(U\Z^m)R(V\Z^n)\sqrt{r(\A)}.
\end{equation}
Write \(\mathcal C_{m,n}\) for the infimum of the right side divided
by \(M^3\) over \(U,V\) and admissible \(\A\).

\begin{theorem}\label{round}
Let \(c_j=\kappa_j^{-2/j}/j\) and \(\g=(2\pi e)^{-1}\). Then
\[
 \mathcal C_{m,n}\ge\sqrt{mn}\,c_n\sqrt{c_m}\sqrt{L_{n,m}},
 \qquad
 \lim_{\min(m,n)\to\infty}
 \frac{\mathcal C_{m,n}}{\sqrt{mn}(\sqrt m+\sqrt n)}=\g^{3/2}.
\]
The limit is unchanged if one requires every law to be centered.
\end{theorem}

\begin{proof}
Each \(A_i\) is positive definite. Otherwise all admissible laws
for row \(i\) would be supported on a fixed proper hyperplane.
Some translate misses that hyperplane since the projection of a
lattice on a line is countable. Now
\(\E\|A_i^{-1/2}w\|^2=n\). Every transformed translate therefore
meets \(\sqrt n\,\bb_n\). Since the volume of a covering set is at
least the covolume of the lattice, we get
\[
 \kappa_n n^{n/2}\ge
       \alpha_i^{-n}|\det V|^{-1}(\det A_i)^{-1/2}.
\]
Taking products yields
\(\gamma\ge c_n|\det U|^{-2/m}|\det V|^{-2/n}\).
The endpoint radii are at least
\(\sqrt{mc_m}|\det U|^{1/m}\) and
\(\sqrt{nc_n}|\det V|^{1/n}\). Multiplication and
Theorem~\ref{main} cancel both determinants and give the claimed
finite bound. Stirling's formula and Lemma~\ref{asym} give the
lower limit.

For the reverse inequality use the two covering statements in
Appendix~\ref{sec:cover}. There is a unit lower triangular \(U\)
with \(R(U\Z^m)^2/m\le \g+o(1)\), and a basis \(V\) with
\(R(V\Z^n)^2/n\le\g+o(1)\) such that every dual translate carries
a centered law of second moment \(v I_n\), \(v=\g+o(1)\).
All rows can then use the same second moment. By \eqref{lag},
\(r(\A)=v L_{n,m}\). This proves the upper limit.
\end{proof}

For \(m=n\), the limiting coefficient of \(\mathcal C_{n,n}/n^{3/2}\)
is \(2(2\pi e)^{-3/2}\). Theorem~\ref{round} concerns the infimum
of the expression in \eqref{cost}. It gives no converse for the
height of a lift using only the representatives actually reached,
or for selections using second moments that change with the history.

\appendix
\section{Covering estimates for the application}\label{sec:cover}

We give short proofs of the two geometric ingredients from the
related preprint \cite{Lift} so that the upper bound in
Theorem~\ref{round} can be checked independently. Neither result
is used in the determinant inequality.

\begin{lemma}\label{unit}
For every \(n\ge2\), there is a real unit lower triangular matrix \(U\)
of order \(n\) with \(R(U\Z^n)^2\le\g n+O(\log n)\), where
\(\g=1/(2\pi e)\).
\end{lemma}
\begin{proof}
We work first in dimension \(d\) and with upper triangular bases.
Write \(B_i=\sqrt{\g i}\,\bb_i\) and \(V_i=|B_i|\asymp i^{-1/2}\),
by Stirling's formula. Consider
\[
 E_d=\{z\in\R^d:\|(z_1,\ldots,z_i)\|^2\le\g i,\ 1\le i\le d\}.
\]
For a point in \(B_d\) the increments \(z_j^2-\g\) have nonpositive
sum. Starting immediately after a maximum of the partial sums,
including the initial zero, makes every cyclic partial sum
nonpositive. Thus \(d\) cyclic copies of \(E_d\) cover \(B_d\),
so \(|E_d|\ge V_d/d\).

Take \(T\) unit upper triangular with entries above the diagonal
independent and uniform in \([0,1)\). Let \(x\) be uniform modulo
\(T\Z^d\). The unit cube is a fundamental domain by reduction
from the last coordinate to the first. For
\(N=\#((x+T\Z^d)\cap E_d)\), unfolding gives
\[
 \E_x N=|E_d|,\qquad
 \E_x N^2=\int_{E_d}\sum_{h\in\Z^d}\one_{E_d}(z+Th)\,dz.
\]
Fix \(z\) and group nonzero \(h\)'s by the last index \(i\) for
which \(h_i=k\ne0\). Conditionally on the leading block of order
\(i-1\), the vector \(k T_{<i,i}\) is uniform modulo its lattice,
since multiplication by \(k\) preserves Haar measure. Summing over
the earlier integer coordinates and averaging the shift integrates
over \(\R^{i-1}\). Keeping just the \(i\)th prefix constraint
bounds the contribution for this \(i\) by
\[
 \sum_{k\ne0} f_i(z_i+k),\qquad
 f_i(t)=\int_{\R^{i-1}}\one_{B_i}(y,t)\,dy .
\]
For \(i=1\) use the interval indicator. The function is even and
nonincreasing on the positive half-line. Comparing the two tails
with their integrals gives an upper bound \(V_i+2\sup f_i\).
For \(i\ge2\) the supremum is
\(V_{i-1}(i/(i-1))^{(i-1)/2}\le\sqrt e\,V_{i-1}\).
Thus \(\E_{T,x} N^2=O(|E_d|\sqrt d)\). By Cauchy--Schwarz there
is a fixed \(T\) for which the image of \(B_d\) covers a fraction
at least \(c/d^2\) of the torus.

Now take \(h=\lceil4\log_2 n\rceil\), \(d=n-h\) for sufficiently
large \(n\). In the torus successively unite the covered set with
a translate of itself. At each step the uncovered fraction can
be squared or better, since averaging the intersection of the
uncovered set with a random translate gives its squared measure.
After \(h\) steps the uncovered fraction is at most
\((1-c/d^2)^{2^h}\le e^{-cn^2}\).
The shortest length is at least one by the last nonzero coordinate.
A torus ball of radius \(1/n\) thus has measure
\(\kappa_d n^{-d}=\exp(-O(n\log n))\), so every point lies within
\(1/n\) of the covered set. Let \(W\) have the \(h\) chosen shifts
as columns and use the basis
\(\left(\begin{smallmatrix}T&W\\0&I_h\end{smallmatrix}\right)\).
Reduce the last coordinates into \([0,1)^h\). Subtracting a subset
of the new columns costs at most \(h\) in those coordinates in
squared norm, while making the old coordinates reducible to norm
at most \(\sqrt{\g d}+1/n\). The asserted bound follows upon
reversing both coordinate orders; enlarging the implied constant covers
smaller \(n\ge2\).
\end{proof}

\begin{lemma}\label{smoothcov}
For all sufficiently large \(n\) there is a unimodular lattice \(L\)
with \(R(L)\le s\), \(\kappa_n s^n=n^{400}\), for which every translate
of \(L^*\) supports a finite centered law with covariance
\(s^2 I_n/(n+2)\). In particular \(s^2/n=\g+O((\log n)/n)\).
\end{lemma}
\begin{proof}
We use the smooth covering theorem of Ordentlich, Regev and Weiss
\cite[Theorem 1.2]{ORW}. For \(n>25\) and \(0<\epsilon,\eta<1\),
a Haar--Siegel random unimodular lattice counts points in all
translates of one given convex body to within relative error
\(\epsilon\), except with probability at most \(\eta\), if its volume
is at least \(C(\epsilon\eta)^{-13/2}n^3\). The dual lattice has
the same distribution, by invariance under inverse transpose.
Take \(\epsilon=n^{-10}\), \(\eta=n^{-17}\). Test the whole ball
\(s\bb_n\) for each lattice. For the dual also test caps in all
directions obtained by normalizing nonzero sums of at most four
signed coordinate vectors, allowing repetitions. In units of \(s\)
the caps have thresholds \(0,\epsilon,\ldots,1\) in the direction
of projection. Retain relative volumes at least \(\epsilon\)
and add a cap of relative volume exactly \(\epsilon\) for each
direction. All tested volumes are at least \(n^{390}\) and the
threshold in the theorem is \(Cn^{178.5}\). A union bound over
\(O(n^{14})\) tests gives simultaneous success for large \(n\).

The whole-ball count gives \(R(L)\le s\). On an arbitrary translate
of \(L^*\), let \(\nu\) be uniform on its points in the ball after
division by \(s\), and \(\sigma\) uniform on \(\bb_n\).
The tested cap probabilities differ by \(O(\epsilon)\). Omitted
caps are contained in the added cap in their direction and satisfy
the same estimate. Consequently all projected moments through
degree four differ by \(O(\epsilon)\). Indeed the positive part of
a projection rounded down to the grid, raised to power \(k\),
is a positive combination of cap indicators with coefficients
summing to one and pointwise error at most \(k\epsilon\).
Use both signs, then the polarization identity
\[
 \prod_{j=1}^k y_{i_j}
 =\frac1{2^k k!}\sum_{\omega\in\{\pm1\}^k}
   \left(\prod_j\omega_j\right)\left(\sum_j\omega_j y_{i_j}\right)^k
\]
to obtain the same estimate for all coordinate moments of order
at most four.

In the Euclidean and Frobenius direct sum
\(\R^n\oplus\Sym_n\) put
\(\phi(y)=(y,yy^{\trp}-I_n/(n+2))\),
\(b=\E_\nu\phi\), and \(G_\pi=\E_\pi\phi\phi^{\trp}\).
Entrywise comparison in the usual orthonormal basis gives
\(\|b\|=O(n\epsilon)\) and
\(\|G_\nu-G_\sigma\|_{\op}=O(n^2\epsilon)\).
For uniform ball measure,
\[
 \langle(a,H),G_\sigma(a,H)\rangle
 =\frac{\|a\|^2}{n+2}+\frac{2}{(n+2)(n+4)}
     \left(\|H\|_F^2-\frac{(\tr H)^2}{n+2}\right).
\]
This follows by diagonalizing \(H\) and using
\(\E_\sigma y_1^4=3\E_\sigma y_1^2y_2^2=3/((n+2)(n+4))\),
from rotational invariance and \(\E_\sigma\|y\|^4=n/(n+4)\).
The smallest eigenvalue is at least \(4/((n+2)^2(n+4))\).
Thus \(\|G_\nu^{-1}\|_{\op}=O(n^3)\). Multiply each probability
by \(1-\langle G_\nu^{-1}b,\phi(y)\rangle\), positive since
\(\|\phi(y)\|\le3\) and \(n^4\epsilon=o(1)\).
The unnormalized mean of \(\phi\) becomes \(b-G_\nu G_\nu^{-1}b=0\).
Normalize and multiply the points by \(s\). The final estimate
for \(s\) follows from Stirling's formula.
\end{proof}

\section*{Disclosure on AI Use}
OpenAI's Codex was used extensively in formulating the results,
developing the proofs and writing this manuscript. In particular,
it proposed the two-argument comparison, the quantitative zero
displacement, the reduction to a scalar Laguerre polynomial and the
application to correlated rows. It also assisted with the covering
arguments, literature searches, bibliographic checks and code for
finite examples. The proofs do not depend on numerical experiments.
The author assumes responsibility for all content.


\begin{thebibliography}{10}

\bibitem{Bhatia}
R.~Bhatia, \href{https://doi.org/10.1515/9781400827787}{\emph{Positive Definite Matrices}},
Princeton University Press, Princeton, NJ, 2007.

\bibitem{Branden}
P.~Br\"and\'en, \emph{Hyperbolic polynomials and the Kadison--Singer
problem}, \href{https://arxiv.org/abs/1809.03255}{arXiv:1809.03255}
(2018).

\bibitem{Cui}
K.~Cui, \emph{Heights and position-dependent prices of integral
tensor lifts}, working paper P09, version 1.0, in
\emph{nfz/math: Tensor Subrank, Arithmetic Tensor Geometry, and
Selected Mathematical Working Papers}, Zenodo (2026).
\doi{10.5281/zenodo.25693012}.

\bibitem{Lift}
K.~Cui, \emph{Integral tensor lifts and lattice coverings with unit
triangular bases},
\href{https://hexagonmath.org/abs/2612.11479}{Hexagon:2612.11479v1}
(2026).

\bibitem{Gurvits}
L.~Gurvits, \emph{The van der Waerden conjecture for mixed discriminants},
Adv. Math. \textbf{200} (2006), 435--454.
\doi{10.1016/j.aim.2004.12.002}.

\bibitem{MSSI}
A.~W.~Marcus, D.~A.~Spielman, and N.~Srivastava,
\emph{Interlacing families I: Bipartite Ramanujan graphs of all
degrees}, Ann. of Math. (2) \textbf{182} (2015), 307--325.
\doi{10.4007/annals.2015.182.1.7}.

\bibitem{MSS}
A.~W.~Marcus, D.~A.~Spielman, and N.~Srivastava,
\emph{Interlacing families II: Mixed characteristic polynomials
and the Kadison--Singer problem},
Ann. of Math. (2) \textbf{182} (2015), 327--350.
\doi{10.4007/annals.2015.182.1.8}.

\bibitem{ORW}
O.~Ordentlich, O.~Regev, and B.~Weiss,
\emph{Bounds on the density of smooth lattice coverings},
J. Anal. Math. \textbf{156} (2025), 301--326.
\doi{10.1007/s11854-025-0367-2}.
We use the numbering of
\href{https://arxiv.org/abs/2311.04644v1}{arXiv:2311.04644v1}.

\bibitem{Wagner}
D.~G.~Wagner, \emph{Multivariate stable polynomials: Theory and
applications}, Bull. Amer. Math. Soc. (N.S.) \textbf{48} (2011),
53--84. \doi{10.1090/S0273-0979-2010-01321-5}.

\bibitem{Xu}
Zhiqiang Xu and Zili Xu, \emph{Counterexamples to a conjecture of Marcus,
Spielman, and Srivastava on mixed characteristic polynomials},
\href{https://arxiv.org/abs/2612.40299v1}{arXiv:2612.40299v1}
(2026).
\end{thebibliography}
\end{document}